\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=27mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{textTOne}{encoding=T1,family=rm*}
\UseMicrotypeSet[expansion]{textTOne}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\cU}{\mathcal U}
\newcommand{\sL}{\mathsf L}
\newcommand{\sD}{\mathsf D}
\newcommand{\vg}{\mathsf v}
\newcommand{\ones}{\mathbf 1}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}

\title[Unions of sets of lengths over hypercubes]{Unions of sets of lengths and\\ maximal elasticity over hypercubes}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}
\subjclass[2020]{Primary 20M13; Secondary 11B75}
\keywords{Unions of sets of lengths, maximal elasticity, minimal zero-sum sequences, Davenport constant, hypercubes}
\date{}

\begin{document}

\begin{abstract}
For $r\ge2$, let $G_0=\pm(\{0,1\}^r\setminus\{0\})\subset\mathbb Z^r$ and let $\mathcal U_k(G_0)$ be the union of all sets of lengths over $G_0$ containing $k$.
In 2014 Baeth, Geroldinger, Grynkiewicz and Smertnig conjectured that $\mathcal U_k(G_0)$ is an interval for all sufficiently large $k$ and proved this for $r=2,3$.
We prove that the conjecture holds in dimension $r$ if and only if $t\mathsf D(G_0)-1\in\mathcal U_{2t}(G_0)$ for some positive integer $t$, where $\mathsf D(G_0)$ is the Davenport constant.
We establish the conjecture for $2\le r\le6$.
For $r=4$, every $\mathcal U_k(G_0)$ with $k\ge2$ is an interval, but every set of lengths with maximal elasticity lacks the integer immediately below its maximum.
\end{abstract}

\maketitle

\section{Introduction}

Let $r\ge 2$ and let
$
 G_0=\pm\bigl(\{0,1\}^r\setminus\{0\}\bigr)\subset\Z^r.
$
A factorization of a nonempty zero-sum sequence $S$ over $G_0$ is a representation of $S$ as a product of minimal zero-sum sequences.
The number of factors is the length of the factorization, and $\sL(S)$ denotes the set of all such lengths.
For $k\in\N=\{1,2,\ldots\}$, let
\[
 \cU_k=\cU_k(G_0)=\bigcup_{S:\,k\in\sL(S)}\sL(S),\qquad
 \lambda_k=\min\cU_k,\qquad \rho_k=\max\cU_k.
\]
All intervals in this paper are intervals of integers.

Unions of sets of lengths arise in the study of direct-sum decompositions of modules.
For a module $M$, let $\operatorname{add}(M)$ be the class of modules isomorphic to direct summands of finite direct sums of $M$.
The isomorphism classes in $\operatorname{add}(M)$ form a monoid under direct sum.
The set of lengths of the class of a module $N$ consists of the possible numbers of indecomposable summands in a direct-sum decomposition of $N$.
Thus the union of the sets of lengths containing $k$ consists of all $l\in\N$ for which there exist indecomposable modules $M_1,\ldots,M_k,N_1,\ldots,N_l$ in $\operatorname{add}(M)$ such that
\[
 M_1\oplus\cdots\oplus M_k\cong N_1\oplus\cdots\oplus N_l.
\]
The isomorphism class of the direct sum may depend on $l$.

The hypercube arises from the ranks of modules at minimal prime ideals.
In the example of Baeth, Geroldinger, Grynkiewicz and Smertnig \cite[Corollary~4.7]{BGGS}, $M$ is a torsion-free module over a one-dimensional analytically unramified Noetherian local domain $R$ whose completion $\widehat R$ has $r+1$ minimal prime ideals $\mathfrak q_1,\ldots,\mathfrak q_{r+1}$.
For each nonempty proper subset $I$ of $\{1,\ldots,r+1\}$, the completion of $M$ has an indecomposable summand $\widehat R/(\bigcap_{i\in I}\mathfrak q_i)$.
Localization at $\mathfrak q_i$ yields the field $\widehat R_{\mathfrak q_i}$ if $i\in I$ and the zero module otherwise.
Hence the rank vector $(a_1,\ldots,a_{r+1})$ of this summand is the indicator vector of $I$.
The differences $(a_1-a_{r+1},\ldots,a_r-a_{r+1})$ run through the nonzero vertices of $\{0,1\}^r$ when $a_{r+1}=0$ and their negatives when $a_{r+1}=1$.
Since ranks are additive under direct sums, a direct sum of such modules has the same rank at every minimal prime ideal of $\widehat R$ if and only if the corresponding sequence over $G_0$ is zero-sum.

In Conjecture~4.4 of Baeth, Geroldinger, Grynkiewicz and Smertnig \cite{BGGS}, the class group of the Krull monoid is free abelian of rank $r$ and the classes containing prime divisors form the set $G_0$ with respect to a basis.
The transfer to zero-sum sequences over $G_0$ preserves sets of lengths \cite[Lemma~2.2 and Proposition~2.3]{BGGS}.
For a Krull monoid in which every class contains a prime divisor, Freeze and Geroldinger \cite[Theorem~4.2]{FG} proved that every union is an interval.
This hypothesis fails in Conjecture~4.4, since only $2(2^r-1)$ of the infinitely many classes contain prime divisors.

Gao and Geroldinger \cite[Theorem~4.2]{GG} proved a structure theorem for unions of sets of lengths in atomic monoids with finite nonempty set of distances and bounded successive differences of the finite upper endpoints.
For the set $G_0$ above, Baeth, Geroldinger, Grynkiewicz and Smertnig \cite[Theorem~4.3]{BGGS} proved that any gaps in $\cU_k$ lie within a bounded distance of one of its endpoints, with a bound depending only on $r$.
In their 2014 preprint, published in 2015, they proposed the following conjecture \cite[Conjecture~4.4]{BGGS}.

\begin{conjecture}\label{conj}
For every $r\ge2$ there is a $k_0\in\N$ such that $\cU_k$ is an interval for every $k\ge k_0$.
\end{conjecture}

Let $D=\sD(G_0)$ be the maximum length of a minimal zero-sum sequence over $G_0$.
By \cite[Theorem~4.3(2)]{BGGS}, the upper endpoint of $\cU_{2t}$ is $\rho_{2t}=tD$ for every $t\ge1$.

Baeth, Geroldinger, Grynkiewicz and Smertnig \cite[Corollary~4.6]{BGGS} proved the conjecture for $r\in\{2,3\}$ with $k_0=2$.
Their proof in dimension three illustrates how different sets of lengths contribute to the same union.
Let $e_1,e_2,e_3$ be the standard basis vectors of $\Z^3$ and let
\[
 U=(e_1+e_2)(e_1+e_3)(e_2+e_3)(-e_1-e_2-e_3)^2.
\]
By \cite[proof of Corollary~4.6]{BGGS}, $D=5$ and $\sL(U(-U))=\{2,5\}$, where $-U$ is obtained by replacing each element of $U$ by its negative.
For $j\in\{2,3\}$ the sequence $V_j=e_1\cdot\ldots\cdot e_j(-e_1-\cdots-e_j)$ is minimal zero-sum.
Since $V_j(-V_j)$ is also a product of $j+1$ pairs of opposite elements, we have $2,j+1\in\sL(V_j(-V_j))$.
Thus $3,4\in\cU_2$, although neither length belongs to $\sL(U(-U))$.
Since $1\notin\cU_2$ and $\rho_2=D=5$, it follows that $\cU_2=[2,5]$.

For monoids with accepted elasticity, Tringali \cite[Theorem~1.2]{T} proved that the patterns in intervals of prescribed length at both ends of the unions are eventually periodic.
Such periodicity still allows a gap at the same distance from an endpoint for infinitely many $k$.
For $G_0$ we determine the only possible position of a gap in $\cU_k$ for all sufficiently large $k$ and reduce the conjecture to a test for one length in one union.

\begin{theorem}\label{main}
Let $r\ge2$.
\begin{enumerate}
\item For all sufficiently large $k$,
\[
 [\lambda_k,\rho_k]\setminus\{\rho_k-1\}\subseteq\cU_k.
\]
For each $\epsilon\in\{0,1\}$, either $\rho_k-1\in\cU_k$ for all sufficiently large $k\equiv\epsilon\pmod 2$ or $\rho_k-1\notin\cU_k$ for all such $k$.
\item Conjecture~\ref{conj} holds in dimension $r$ if and only if
\[
 tD-1\in\cU_{2t}\qquad\text{for some }t\in\N.
\]
\item For all sufficiently large $k$, $\lambda_{k+D}=\lambda_k+2$.
Conjecture~\ref{conj} holds in dimension $r$ if and only if $(\lambda_k)_{k\ge1}$ is eventually nondecreasing.
\end{enumerate}
\end{theorem}

The eventual recurrences $\rho_{k+2}=\rho_k+D$ and $\lambda_{k+D}=\lambda_k+2$ also follow from Freeze and Geroldinger \cite[Lemmas~3.4(2) and~3.5(3)]{FG}, since $\rho_{2t}/(2t)=D/2$ for every $t\ge1$.
The proof of Theorem~\ref{main} determines when $\lambda_{k+1}<\lambda_k$ for large $k$ and yields an explicit value of $t$ for the test in part~(2).
The test can also be expressed in terms of minimal zero-sum sequences of lengths $3,4,D-2$ and $D-1$ and the multiplicities in sequences of length $D$.

The elasticity of $\sL(S)$ is $\rho(\sL(S))=\max\sL(S)/\min\sL(S)$.
Its maximum over all $S$ is $D/2$.
In the discussion following their conjecture, Baeth, Geroldinger, Grynkiewicz and Smertnig \cite[Section~4]{BGGS} observed that the existence of an interval $\sL(S)$ with maximal elasticity would imply Conjecture~\ref{conj}, by a theorem of Freeze and Geroldinger \cite[Theorem~3.7(1)]{FG}.

For finite abelian groups, Geroldinger and Zhong \cite{GZ} studied long arithmetical progressions in sets of lengths $L$ with maximal elasticity.
Yazdonov \cite[Theorem~1.2(1)]{Y} proved that $\max L-1\notin L$ whenever the group is cyclic of even order at least four.
Over $C_4^3$, Geroldinger, Lin and Yang \cite[Theorem~5.6(2)]{GLY} proved that both $[2k,10k-2]\cup\{10k\}$ and $[2k,10k]$ are sets of lengths with maximal elasticity for every $k\in\N$.
In dimension four we prove that every $\cU_k$ with $k\ge2$ is an interval, although no set of lengths with maximal elasticity over $G_0$ is an interval.

\begin{theorem}\label{low}
Conjecture~\ref{conj} holds for $2\le r\le6$.
If $r=4$, then $D=9$, every $\cU_k$ with $k\ge2$ is an interval, and
\[
 \rho_3=11,\qquad \rho_{2m}=9m\ (m\ge1),\qquad
 \rho_{2m+1}=9m+3\ (m\ge2).
\]
In dimension four every $S$ with $\rho(\sL(S))=9/2$ satisfies
$\max\sL(S)-1\notin\sL(S)$.
\end{theorem}

In Proposition~\ref{universal} we show that in dimension four there exists a single sequence $S_0$ with $\sL(S_0)=[4,16]\cup\{18\}$ such that multiplying any sequence of maximal elasticity by $S_0$ yields a set of lengths missing only the integer immediately below its maximum.
The minimum $4$ is optimal among sequences of maximal elasticity having this property.
This is related to the multiplication results in \cite[Theorems~1.1 and~1.2]{Y} and \cite[Theorem~5.6(3)]{GLY}, but the missing upper length cannot be attained in the present setting.
We characterize the existence of an interval with maximal elasticity in Theorem~\ref{maximal}.
For a minimal zero-sum sequence $U$ of length $D$, we prove that $U^2$ has a unique factorization if and only if $|\supp(U)|=r+1$.
If the minimum support size among these sequences is $r+3$, the criterion for the existence of an interval with maximal elasticity reduces to the existence of a zero-sum sequence of length three over the union of their supports.
For $2\le r\le5$ we prove eventual intervality without enumeration.
The exact results in dimension four and the proof in dimension six include finite computations.
The accompanying supplement contains the two verification programs, also available as the directly executable files \texttt{four.cjs} and \texttt{six.cjs}.

\section{Zero-sum sequences over the hypercube}\label{secpre}

Let $\N_0=\N\cup\{0\}$.
A sequence $S=g_1\cdot\ldots\cdot g_l$ over $G_0$ is an unordered product, with repetitions allowed.
Its length is $|S|=l$, its sum is $\sigma(S)=\sum_{i=1}^l g_i$, and $-S=(-g_1)\cdot\ldots\cdot(-g_l)$.
The empty sequence has length and sum zero.
For $g\in G_0$, let $\vg_g(S)$ be its multiplicity in $S$ and let $\supp(S)=\{g\in G_0:\vg_g(S)>0\}$.
If $T\mid S$, then $T$ is a subsequence of $S$ and $ST^{-1}$ is the sequence obtained by removing $T$ from $S$.
A sequence is zero-sum if its sum is zero.
A nonempty zero-sum sequence is minimal if none of its nonempty proper subsequences is zero-sum.
All factorizations are considered up to the order of the factors.

There are only finitely many minimal zero-sum sequences over $G_0$.
Indeed, every infinite sequence in $\N_0$ has an infinite nondecreasing subsequence.
Successive restriction to such a subsequence for each multiplicity would yield two distinct minimal zero-sum sequences one of which divides the other.
Thus $D$ is finite.
We denote by $\mathcal A_D$ the set of all minimal zero-sum sequences of length $D$, and let
\[
 X=\bigcup_{U\in\mathcal A_D}\supp(U).
\]
In particular $X=-X$.
Since $e_1 e_2(-e_1-e_2)$ is minimal zero-sum for the first two standard basis vectors $e_1,e_2$, we have $D\ge3$.

For nonempty zero-sum sequences $S,T$ we have $\sL(S)+\sL(T)\subseteq\sL(ST)$.
Consequently, for all $i,j\ge1$,
\begin{equation}\label{sum}
 \cU_i+\cU_j\subseteq\cU_{i+j},\qquad
 j\in\cU_i\ \Longleftrightarrow\ i\in\cU_j,\qquad
 \rho_{i+1}\ge\rho_i+1.
\end{equation}
Indeed, $\cU_1=\{1\}$, and the equivalence follows from the definition.
Every factor has length between $2$ and $D$.
Thus $2\max\sL(S)\le |S|\le D\min\sL(S)$, and $\rho_k\le kD/2$.
If $U\in\mathcal A_D$, then $U(-U)$ has factorizations of lengths $2$ and $D$, the latter consisting of pairs $g(-g)$.
It follows that $D/2$ is the maximal elasticity and that
\begin{equation}\label{endpoints}
 \{2,3,D\}\subseteq\cU_2,\qquad
 \rho_{2m}=mD,\qquad
 mD+1\le\rho_{2m+1}\le mD+\lfloor D/2\rfloor
 \quad(m\ge1).
\end{equation}
In particular, the product of $e_1e_2(-e_1-e_2)$ and its negative shows that $3\in\cU_2$.
Equality $\rho(\sL(S))=D/2$ holds precisely when $S$ has a factorization into members of $\mathcal A_D$ and a factorization into pairs $g(-g)$.

Let $n=r+1$ and let $[m]=\{1,\ldots,m\}$ for $m\in\N$.
We identify $\Z^n/\Z\ones$ with $\Z^r$ by the homomorphism
\[
 (z_1,\ldots,z_n)\longmapsto(z_1-z_n,\ldots,z_{n-1}-z_n),
 \qquad \ones=(1,\ldots,1).
\]
For $A\subseteq[n]$, let $x_A$ be the image of its indicator vector and let $x_p=x_{\{p\}}$ for $p\in[n]$.
The nonempty proper subsets of $[n]$ correspond bijectively to the elements of $G_0$, and $x_{A^c}=-x_A$, where $A^c=[n]\setminus A$.
A sequence over $G_0$ is zero-sum precisely when each point belongs to the same number of the corresponding sets, counted with multiplicity.
Every permutation of $[n]$ induces an automorphism preserving $G_0$, and hence preserves $X$.

In the terminology of Graver \cite[Sections~1 and~2]{Gr}, a minimal zero-sum sequence $U$ corresponds to an indecomposable exact cover of $[n]$ by nonempty proper subsets.
Its weight is $|U|$, and its depth is the common number of sets containing each point.
If the depth is $h$, replacing $U$ by $-U$ preserves the weight and changes the depth to $|U|-h$.
In the notation of Seelinger, Sissokho, Spence and Vanden Eynden \cite[Section~1]{SSSV}, we have $D=\ell(n,1)$.
Indeed, a binary matrix with $n$ columns is level if all its column sums are equal.
A level matrix is irreducible if no nonempty proper subset of its rows forms a level matrix.
An irreducible level matrix with at least two rows has no constant row.
Thus its rows are the indicator vectors of the sets corresponding to a minimal zero-sum sequence, and conversely.
Since $D\ge3$, the maximum number of rows is $D$.

\begin{lemma}\label{split}
Let $U\in\mathcal A_D$ and $x_A\mid U$.
If $\varnothing\ne B\subsetneq A$, there is a $T\mid Ux_A^{-1}$ with $\sigma(T)=-x_B$.
For every $B\subseteq A$ or $B\subseteq A^c$, some subsequence of $U$ has sum $x_B$.
In particular,
\[
 \langle\supp(U)\rangle=\Z^r\qquad\text{and}\qquad |\supp(U)|\ge r+1.
\]
\end{lemma}
\begin{proof}
Suppose $\varnothing\ne B\subsetneq A$ and replace one $x_A$ in $U$ by $x_B$ and $x_{A\setminus B}$.
The resulting zero-sum sequence of length $D+1$ has a nonempty proper zero-sum subsequence.
It contains exactly one of the two new positions, since otherwise it or its complement is a nonempty zero-sum subsequence of $Ux_A^{-1}$.
Passing to the complement if necessary, we obtain $x_BT$ with $\sigma(T)=-x_B$.

For $B\subsetneq A$ nonempty, $UT^{-1}$ has sum $x_B$.
The cases $B=\varnothing,A$ follow from the empty sequence and the single element $x_A$.
For $B\subseteq A^c$, the same argument with $-U$ and $x_{A^c}$ yields a subsequence of $-U$ with sum $x_B$.
Its negative has sum $-x_B$ and the complement of this negative in $U$ has sum $x_B$.
In particular, the subgroup generated by $\supp(U)$ contains $x_1,\ldots,x_r$, the standard basis of $\Z^r$.
The multiplicities of $U$ provide a nonzero relation among these support elements, so there are at least $r+1$ of them.
\end{proof}

\begin{lemma}\label{merge}
Let $U\in\mathcal A_D$.
If two positions of $U$ have sum in $G_0$, then there is a minimal zero-sum sequence of length $D-1$ and $D-1\in\cU_2$.
For $2\le r\le5$ every $U\in\mathcal A_D$ has two such positions.
\end{lemma}
\begin{proof}
Replacing the two positions by their sum preserves minimality, since a zero-sum subsequence containing the new element lifts by restoring both positions.
For the resulting sequence $V$ we have $2,D-1\in\sL(V(-V))$.
In the set representation, disjoint sets or two sets with union $[n]$ permit this replacement.
Indeed, their sum corresponds to the union in the first case and the intersection in the second.
The two sets cannot be complementary since $D\ge3$.

Suppose no such pair exists.
Replacing $U$ by $-U$ if necessary, we may assume that each point occurs $h\le D/2$ times.
For every $x_A\mid U$, the other $D-1$ sets intersect $A$, whence
\begin{equation}\label{intersect}
 |A|(h-1)\ge D-1.
\end{equation}
Thus every set has size at least three.
Their average size is $nh/D\le n/2$, which excludes $n\le5$.
If $n=6$, every set has size three.
Then the sum of the coordinates of each $x_A\mid U$ is divisible by three, since it is $|A|-6\ones_A(6)$.
This contradicts Lemma~\ref{split}.
\end{proof}

The next lemma is a slight sharpening, in the present setting, of the argument in \cite[proof of Lemma~3.4]{Y}.

\begin{lemma}\label{intervalpowers}
Let $S$ be a nonempty zero-sum sequence over $G_0$ with $\rho(\sL(S))=D/2$, and let $k=\min\sL(S)$ and $l=\max\sL(S)$.
If $k+1,l-1\in\sL(S)$, then $\sL(S^h)=[hk,hl]$ for every integer $h\ge\max\{1,l-k-2\}$.
\end{lemma}
\begin{proof}
Let $\delta=l-k\ge1$.
Since $\{0,1,\delta-1,\delta\}\subseteq\sL(S)-k$, for every $h\ge1$ we have
\[
 \bigcup_{i=0}^h\big(i(\delta-1)+[0,h]\big)=h\{0,1,\delta-1,\delta\}\subseteq\sL(S^h)-hk,
\]
where $h\{0,1,\delta-1,\delta\}$ denotes the $h$-fold sumset.
If $h\ge\delta-2$, consecutive intervals overlap or have consecutive endpoints, and their union is $[0,h\delta]$.
Since $|S^h|=hkD=2hl$, the bounds on factor lengths imply $\sL(S^h)\subseteq[hk,hl]$, proving the assertion.
\end{proof}

\section{The possible gap in a union}\label{secunions}

We first construct factorizations whose lengths fall short of the even upper endpoint by two and three.
Together with $2,3\in\cU_2$, they cover the entire interval from $2m$ to $mD-2$ once $m\ge 2D$.
The additional relation $6D\in\cU_{13}$ serves a different purpose: it yields $mD\in\cU_{2m+1}$ for $m\ge6$ and will be needed in the proof of \eqref{minimum} when $i=j+1$ and $\rho_i=k+1$.

\begin{lemma}\label{six}
We have
\[
 \{6D-3,6D-2,6D\}\subseteq\cU_{12}
 \qquad\text{and}\qquad 6D\in\cU_{13}.
\]
\end{lemma}
\begin{proof}
If $D-1\in\cU_2$, adding six elements of $\{D-1,D\}$ yields $[6D-6,6D]\subseteq\cU_{12}$.
Adding $1\in\cU_1$ to $6D-1$ proves the last assertion.
Thus we may suppose that $D-1\notin\cU_2$.
By Lemma~\ref{merge}, $r\ge6$ and no two positions of any $U\in\mathcal A_D$ have sum in $G_0$.
If $x_p\mid U$, some set in $U$ must omit $p$, since otherwise every point would occur $D$ times.
This set and $\{p\}$ would be disjoint and could not be complementary, a contradiction.
Thus $X$ contains no $x_p$, and $X=-X$ implies $2\le |A|\le n-2$ for every $x_A\in X$.

Let $x_A\in X$ and let $B\subseteq[n]\setminus\{1,2,3,4\}$ have size $|A|-2$.
For $1\le i<j\le4$ let $g_{ij}=x_{B\cup\{i,j\}}$.
All six elements belong to $X$ by permutation of the points.
The sequences
\[
 P_1=g_{12}g_{34},\qquad P_2=g_{13}g_{24},\qquad P_3=g_{14}g_{23}
\]
have equal sums.
The six sets are distinct and have the same intersection $B$ with $[n]\setminus[4]$.
Since $n\ge7$, no two are complementary.
For distinct $i,j\in\{1,2,3\}$, the sequence $F_{ij}=P_i(-P_j)$ is therefore zero-sum of length four with no pair of opposite elements, and hence minimal.

For $1\le i<j\le4$ let $U_{ij}\in\mathcal A_D$ contain $g_{ij}$ and let $S=\prod_{1\le i<j\le4}U_{ij}(-U_{ij})$.
Then $12,6D\in\sL(S)$.
Replacing the four pairs in $P_1(-P_1)P_2(-P_2)$ by $F_{12}F_{21}$ yields $6D-2\in\sL(S)$.
The identity
\[
 P_1(-P_1)P_2(-P_2)P_3(-P_3)=F_{12}F_{23}F_{31}
\]
yields $6D-3\in\sL(S)$.
Now $13\in\sL(SF_{21})$.
In the factorization of length $6D-3$ followed by $F_{21}$, replacing $F_{12}F_{21}$ by four pairs yields length $6D$.
\end{proof}

\begin{lemma}\label{even}
If $m\ge6$, then $mD\in\cU_{2m+1}$.
If $m\ge2D$, then
\[
 [2m,mD-2]\cup\{mD\}\subseteq\cU_{2m}.
\]
\end{lemma}
\begin{proof}
By \eqref{sum}, adding $D\in\cU_2$ to $6D\in\cU_{13}$ a total of $m-6$ times yields $mD\in\cU_{2m+1}$.
For the second assertion, consider the differences $mD-l$ with $l\in\cU_{2m}$.
For $0\le j\le m$, use $j$ summands from $\{2,3\}\subseteq\cU_2$ and divide the remaining $m-j$ pairs of indices into $h_j=\lfloor(m-j)/6\rfloor$ groups of six and fewer than six remaining pairs.
Use Lemma~\ref{six} on each group and $D$ on each remaining pair.
The resulting differences include
\[
 [j(D-3),j(D-2)]+\bigl(\{0\}\cup[2,3h_j]\bigr).
\]
Indeed, the sums of exactly $i$ numbers from $\{2,3\}$ fill $[2i,3i]$, and these intervals have no gaps between them for $1\le i\le h_j$.
An interval $[a,b]$ with $a>b$ is empty.

For $j\ge1$ the displayed set is $[j(D-3),j(D-2)+3h_j]$, since the first summand contains two consecutive integers.
For $j=0$ only $1$ is missing from $[0,3h_0]$.
For $0\le j<m$ we have
\[
 j+3h_j\ge (m+j-5)/2\ge D-5/2>D-3.
\]
Thus the right endpoint for $j$ is at least the left endpoint for $j+1$.
For $j=m$ the right endpoint is $m(D-2)$, proving the assertion.
\end{proof}

We next determine which lengths at a prescribed distance from the upper endpoint occur for all large indices of a specified parity.
Let $G_+=\{0,1\}^r\setminus\{0\}$ and define
\[
 z(S)=\bigl(\vg_g(S)-\vg_{-g}(S)\bigr)_{g\in G_+},\qquad
 H=\langle z(U)-z(V):U,V\in\mathcal A_D\rangle\subseteq\Z^{G_+}.
\]
Thus $z(S)=0$ if and only if $S$ is a product of pairs $g(-g)$.
Since $-W\in\mathcal A_D$ and $z(V)-z(W)=z(V)+z(-W)$ for $V,W\in\mathcal A_D$, every generator of $H$ is a sum of two vectors $z(U)$.
Conversely, an even number of such vectors can be grouped into pairs of the form $z(V)+z(-W)$, so $H$ consists precisely of all such even sums, including the empty sum.
In particular $2z(U)\in H$, and all $z(U)$ with $U\in\mathcal A_D$ belong to the same coset of $H$.

For $\epsilon\in\{0,1\}$ let
\[
 \mathcal D_\epsilon=\{kD-2l:k\in\N,\ k\equiv\epsilon\pmod 2,\ l\in\cU_k\}.
\]
Both sets are contained in $\N_0$, and $\mathcal D_0+\mathcal D_\epsilon\subseteq\mathcal D_\epsilon$ by \eqref{sum}.
Let $q=\rank H$.
We have $1\le q\le 2^r-1-r$, since $2z(U)\ne0$ for $U\in\mathcal A_D$ and $H$ is contained in the kernel of the epimorphism $(u_g)_{g\in G_+}\mapsto\sum_{g\in G_+}u_gg$ onto $\Z^r$.
For an explicit sufficient bound on $k$, let
\begin{equation}\label{bound}
 N=2\bigl(1+q(D+2)\bigr)(2D)^q+7D+3.
\end{equation}

\begin{proposition}\label{cost}
Let $U\in\mathcal A_D$, $\epsilon\in\{0,1\}$ and $d\in[0,D]$.
Then $d\in\mathcal D_\epsilon$ if and only if there are minimal zero-sum sequences $A_1,\ldots,A_a,B_1,\ldots,B_b$, with $a,b\in\N_0$, $|A_i|<D$ and $|B_j|>2$, such that $A=A_1\cdot\ldots\cdot A_a$ and $B=B_1\cdot\ldots\cdot B_b$ satisfy
\begin{align}
 \sum_{i=1}^a(D-|A_i|)+\sum_{j=1}^b(|B_j|-2)&=d,\label{deficit}\\
 \vg_g(B)&\le\vg_g(A)\quad(g\in G_0\setminus X),\label{offX}\\
 z(B)-z(A)-(\epsilon-a)z(U)&\in H.\label{coset}
\end{align}
If $d\in\mathcal D_\epsilon$, then $(kD-d)/2\in\cU_k$ for all $k\ge N$ of parity $\epsilon$, with $N$ as in \eqref{bound}.
\end{proposition}
\begin{proof}
Let $d=kD-2l$ with $k\equiv\epsilon\pmod2$ and $l\in\cU_k$.
Consider two factorizations of the same sequence, one of length $k$ and one of length $l$.
Let $A$ be the product of the factors of length less than $D$ in the first and $B$ the product of the factors of length greater than two in the second.
Comparing the total numbers of elements yields \eqref{deficit}.
Only $A$ can contribute elements of $G_0\setminus X$ to the first factorization, whence \eqref{offX}.
The $k-a$ other factors in the first factorization contribute $(k-a)z(U)$ modulo $H$, while pairs in the second contribute zero.
Since $2z(U)\in H$, this proves \eqref{coset}.

Conversely, suppose \eqref{deficit}--\eqref{coset} hold.
Let $\eta\in\{0,1\}$ satisfy $\eta\equiv\epsilon-a\pmod2$.
Then
\[
 v=z(B)-z(A)-\eta z(U)\in H,\qquad
 \|v\|_1\le |A|+|B|+D\le(d+1)D,
\]
since $a+b\le d$.
We bound the number of differences of the form $z(V)-z(W)$ with $V,W\in\mathcal A_D$ needed to represent $v$.

From the full set of these differences let $v_1,\ldots,v_q$ be linearly independent and let $H_0=\langle v_1,\ldots,v_q\rangle$.
There are $q$ coordinates on which the determinant of these vectors has nonzero absolute value $l_0$.
Since $v_1,\ldots,v_q$ form a basis of the rational span of $H$, projection onto these coordinates is injective on $H$.
The projection of $H_0$ has index $l_0$ in $\Z^q$, whence $|H/H_0|\le l_0$.
For $V,W\in\mathcal A_D$ we have $\|z(V)-z(W)\|_2\le\|z(V)-z(W)\|_1\le2D$, so $l_0\le(2D)^q$ by Hadamard's inequality.
A shortest sum representing $v+H_0$ in the quotient contains at most $l_0-1$ differences, since its partial sums, including the empty sum, are distinct.
Let $w$ be their sum in $H$ and let $v-w=\sum_{i=1}^q c_i v_i$.
Cramer's rule in the chosen coordinates and Hadamard's inequality yield
\[
 |c_i|\le
 \frac{\big((d+1)D+2D(l_0-1)\big)(2D)^{q-1}}{l_0}
 \le (D+2)(2D)^q.
\]
Both signs of each difference are available.
Hence at most $\big(1+q(D+2)\big)(2D)^q$ differences suffice.

We now construct the two factorizations.
Replace each difference $z(V)-z(W)$ by the sequence $V(-W)$ and multiply the resulting sequences by $U^\eta$ to obtain $T$ with $z(AT)=z(B)$.
For each $g$ with $\vg_g(AT)<\vg_g(B)$ we have $g\in X$ by \eqref{offX}.
For each missing position we can therefore multiply by $V(-V)$ with $V\in\mathcal A_D$ and $g\mid V$.
This preserves the signed multiplicities and requires at most $2|B|\le6d$ further factors of length $D$, since $|B_j|\le3(|B_j|-2)$.
Multiply once more by $U(-U)$ to ensure that the sequence is nonempty.
The resulting sequence $S$ satisfies $B\mid S$ and $z(SB^{-1})=0$.

The factorization consisting of the $A_i$ and the factors of length $D$ has length $k'\equiv\epsilon\pmod2$ with
\[
 k'\le a+\eta+2\big(1+q(D+2)\big)(2D)^q+6d+2\le N.
\]
The other factorization consists of the $B_j$ and the pairs in $SB^{-1}$.
By \eqref{deficit} its length is $(k'D-d)/2$.
For every $k\ge N$ of the same parity, the product $S(U(-U))^{(k-k')/2}$ has factorizations of lengths $k$ and $(k'D-d)/2+(k-k')D/2=(kD-d)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
We first determine the upper endpoints and the possible gap immediately below them.
Let $d_\epsilon=\min\mathcal D_\epsilon$.
Then $d_0=0$ and $0\le d_1\le D-2$, since $1\in\cU_1$.
Both $d_\epsilon$ and $d_\epsilon+2$ are at most $D$.
By Proposition~\ref{cost}, for $k\ge N$ with $k\equiv\epsilon\pmod2$ we have
\begin{equation}\label{stable}
 \rho_k=\frac{kD-d_\epsilon}{2},\qquad
 \rho_k-1\in\cU_k\ \Longleftrightarrow\ d_\epsilon+2\in\mathcal D_\epsilon.
\end{equation}
In particular, $\rho_{k+2}=\rho_k+D$ for $k\ge N$.
Let $m_0=\lfloor N/2\rfloor$ and $c=(D-d_1)/2$.
Then $1\le c\le\lfloor D/2\rfloor$ and $\rho_{2m+1}=mD+c$ for $m\ge m_0$.

We next show that $[k,\rho_k-2]\subseteq\cU_k$ for $k\ge 2(m_0+2D)$.
For even $k$ this follows from Lemma~\ref{even}.
For $k=2m+1$ with $m\ge m_0+2D$, adding $1$ to the even interval in Lemma~\ref{even} yields $[2m+1,mD-1]\subseteq\cU_{2m+1}$.
Adding $\rho_{2m_0+1}$ to the corresponding interval for $2(m-m_0)$ yields
\[
 [2(m-m_0)+m_0D+c,mD+c-2]\subseteq\cU_{2m+1}.
\]
There is no gap between these intervals since $(m-m_0)(D-2)\ge c$.

For the lower part of the union, let
\begin{equation}\label{kzero}
 k\ge k_0=D(m_0+2D+1),\qquad j=\min\{i\in\N:\rho_i\ge k\}.
\end{equation}
By \eqref{endpoints}, $2k/D\le j\le 2\lceil k/D\rceil$.
In particular $j-1\ge 2(m_0+2D)$ and $j+1\le k$.
If $j<i\le k$, then $\rho_i\ge k+i-j$ by \eqref{sum}.
Thus $k\in[i,\rho_i-2]\subseteq\cU_i$ unless $i=j+1$ and $\rho_i=k+1=\rho_j+1$.
In this last case $i$ cannot be even, since $\rho_{2m}-\rho_{2m-1}=D-c\ge2$ for these indices.
Hence $i=2m+1$ and $k=\rho_j=\rho_{2m}=mD$.
The relation $6D\in\cU_{13}$ in Lemma~\ref{six}, combined with $m-6$ summands $D\in\cU_2$ as in Lemma~\ref{even}, yields $k\in\cU_i$.
By symmetry $[j+1,k]\subseteq\cU_k$, and no index smaller than $j$ belongs to $\cU_k$.
Consequently
\begin{equation}\label{minimum}
 \lambda_k=
 \begin{cases}
 j+1 & \text{if } k=\rho_j-1\notin\cU_j,\\
 j & \text{otherwise}.
 \end{cases}
\end{equation}
In particular $[\lambda_k,k]\subseteq\cU_k$.
Together with \eqref{stable} this proves part~(1).

For part~(2), eventual intervality implies $tD-1\in\cU_{2t}$ for all sufficiently large $t$.
Conversely, if $tD-1\in\cU_{2t}$ for some $t$, then $2\in\mathcal D_0$.
Since $\mathcal D_0+\mathcal D_\epsilon\subseteq\mathcal D_\epsilon$, we have $d_\epsilon+2\in\mathcal D_\epsilon$ for both parities.
Now part~(1) and \eqref{stable} imply the required intervality for $k\ge k_0$.
By Proposition~\ref{cost} one can test the condition with $t=\lceil N/2\rceil$.
Because the sufficient bound \eqref{bound} depends on $D$ and $q$ through $(2D)^q$, the equivalent test in Corollary~\ref{four} is often more direct.

Finally, when $k$ increases to $k+D$, the index $j$ in \eqref{kzero} increases to $j+2$, since $\rho_{j-1}<k\le\rho_j$ and $\rho_{i+2}=\rho_i+D$ for $i\ge j-1$.
The two cases of \eqref{minimum} are preserved by \eqref{stable}, proving $\lambda_{k+D}=\lambda_k+2$.
In the first case of \eqref{minimum}, $k+1=\rho_j$ and $\lambda_{k+1}=j$.
In the second case $\lambda_{k+1}\ge j=\lambda_k$.
If a sufficiently large $\cU_i$ has a gap at $k=\rho_i-1$, then $i\ge j$ by \eqref{kzero}, and $i\le k$ since $\rho_i\ge i+1$ for $i\ge2$.
The inclusion $[j+1,k]\subseteq\cU_k$ forces $i=j$.
Thus each such gap produces a decrease of $\lambda_k$, and every sufficiently late decrease comes from such a gap.
This proves part~(3).
\end{proof}

The case $d=2$ of Proposition~\ref{cost} has a short description in terms of individual sequences.

\begin{corollary}\label{four}
Let $U\in\mathcal A_D$.
Conjecture~\ref{conj} holds in dimension $r$ if and only if at least one of the following conditions holds.
\begin{enumerate}
\item There is a minimal zero-sum sequence of length $D-1$.
\item There is a zero-sum sequence of length three over $X$.
\item There is a minimal zero-sum sequence $F$ of length four with $z(F)\in H$.
\item There is a minimal zero-sum sequence $E$ of length $D-2$ with $z(E)-z(U)\in H$.
\end{enumerate}
\end{corollary}
\begin{proof}
By Theorem~\ref{main}(2) the condition to test is $2\in\mathcal D_0$.
Consider \eqref{deficit} with $d=2$ and $\epsilon=0$.
If one of the $A_i$ has length $D-1$, then (1) holds.
If (1) fails and $a>0$, then $a=1$, $b=0$ and $|A_1|=D-2$.
Then \eqref{coset} is (4).
If $a=0$, all elements of $B$ belong to $X$ by \eqref{offX}.
There are either two factors of length three or one of length four, and in the latter case $z(B)\in H$.

Conversely, if $|V|=D-1$ and $V$ is minimal zero-sum, then $V(-V)$ shows that $D-1\in\cU_2$.
Under (2), let $T=g_1g_2g_3$ be zero-sum over $X$.
It is minimal, since $0\notin G_0$.
For $i\in[1,3]$ let $U_i\in\mathcal A_D$ contain $g_i$.
In $S=\prod_{i=1}^3 U_i(-U_i)$ we can remove $T(-T)$ and factor the rest into $3D-3$ pairs.
Thus
\begin{equation}\label{three}
 \{6,3D-1,3D\}\subseteq\sL(S).
\end{equation}
Under (3), $F$ contains no pair of opposite elements, so $z(F)\in H$ implies $\supp(F)\subseteq X$.
Thus \eqref{deficit}--\eqref{coset} hold for $B=F$ and the empty sequence $A$.
Under (4) they hold for $A=E$ and the empty sequence $B$, since $z(U)-z(E)\in H$.
In both cases $2\in\mathcal D_0$ by Proposition~\ref{cost}.
\end{proof}

\section{Intervals with maximal elasticity}\label{secmax}

For a set of lengths with maximal elasticity, the two lengths adjacent to its endpoints impose different conditions.
The signed multiplicities $z(S)$ suffice to test whether a sequence is a product of pairs.
At the lower endpoint we also need the individual multiplicities.
Let
\[
 \nu(S)=(\vg_g(S))_{g\in G_0},\qquad
 K=\langle\nu(U):U\in\mathcal A_D\rangle\subseteq\Z^{G_0}.
\]

\begin{theorem}\label{maximal}
The following conditions are equivalent.
\begin{enumerate}
\item There is a nonempty zero-sum sequence $S$ such that $\rho(\sL(S))=D/2$ and $\sL(S)$ is an interval.
\item There exist $t\ge1$ and $U_1,\ldots,U_t\in\mathcal A_D$ such that
\[
 \sL\Bigl(\prod_{i=1}^t U_i(-U_i)\Bigr)=[2t,tD].
\]
\item There is a zero-sum sequence of length three over $X$ and there are minimal zero-sum sequences $E_1,\ldots,E_a$ of lengths less than $D$ such that
\begin{equation}\label{left}
 \sum_{i=1}^a(D-|E_i|)=D,\qquad
 \nu(E_1\cdot\ldots\cdot E_a)\in K.
\end{equation}
\end{enumerate}
Moreover, if $X$ admits no zero-sum sequence of length three, then every $S$ with $\rho(\sL(S))=D/2$ satisfies $\max\sL(S)-1\notin\sL(S)$.
\end{theorem}
\begin{proof}
For the upper endpoint we adapt the argument for $C_4^3$ in \cite[proof of Lemma~5.4]{GLY}.
Let $S$ have maximal elasticity, with $k=\min\sL(S)$ and $l=\max\sL(S)$.
Then $2l=|S|=kD$, $\supp(S)\subseteq X$, and $z(S)=0$.
Every factorization of $S$ of length $l-1$ contains a factor of length three over $X$.
Otherwise, since $|S|-2(l-1)=2$, such a factorization consists of $l-2$ pairs and one factor $F$ of length four.
Then $z(F)=z(S)=0$, so $F$ is a product of two pairs, a contradiction.

Suppose now that $\sL(S)$ is an interval.
Since $l>k$, we have $l-1,k+1\in\sL(S)$, and hence $X$ admits a zero-sum sequence of length three.
Let $E_1,\ldots,E_a$ be the factors of length less than $D$ in a factorization of $S$ of length $k+1$.
Then $\sum_i(D-|E_i|)=(k+1)D-|S|=D$.
The factorization of length $k$ shows that $\nu(S)\in K$.
Subtracting the multiplicity vectors of the factors of length $D$ in the factorization of length $k+1$ proves \eqref{left} and hence (3).

We next construct a sequence having both its minimum length and the next length in its set of lengths.
Assume (3) and let $E=E_1\cdot\ldots\cdot E_a$.
Then $|E|=(a-1)D>0$.
By separating the positive and negative summands in an integral representation of $\nu(E)$ in $K$, we obtain two products $V,W$ of members of $\mathcal A_D$ such that $\nu(E)=\nu(V)-\nu(W)$.
Thus $V=EW$, where $W$ may be empty.
If $V$ consists of $p$ factors of length $D$, then $W$ consists of $p-a+1$ such factors.
Consequently
\[
 \{2p,2p+1,pD\}\subseteq\sL(V(-V)),
\]
since $E_1\cdot\ldots\cdot E_a W(-V)$ yields a factorization of length $a+(p-a+1)+p$.

For the two upper lengths, let $T$ be the product of three sequences $U_i(-U_i)$ constructed in \eqref{three}.
For $S=V(-V)T$, $k=2p+6$ and $l=(p+3)D$, we have
\[
 \{k,k+1,l-1,l\}\subseteq\sL(S)\subseteq[k,l].
\]
Since $l/k=D/2$, Lemma~\ref{intervalpowers} yields $\sL(S^h)=[hk,hl]$ for every $h\ge\max\{1,l-k-2\}$.
Thus (2) holds with $t=h(p+3)$, and (2) implies (1) since $tD/(2t)=D/2$.
\end{proof}

The test in Theorem~\ref{maximal}(3) is finite, since $a\le D$ and there are only finitely many minimal zero-sum sequences.
The following special case uses only two members of $\mathcal A_D$.

\begin{corollary}\label{twothree}
If $V,W\in\mathcal A_D$ and $3\in\sL(VW)$, then an interval with maximal elasticity exists if and only if $X$ admits a zero-sum sequence of length three.
In particular, such an interval exists if some $U\in\mathcal A_D$ contains two positions whose sum belongs to $X$.
\end{corollary}
\begin{proof}
In a factorization of $VW$ of length three the factors of length less than $D$ satisfy \eqref{left}, since $3D-|VW|=D$ and $\nu(VW)\in K$.
The first assertion follows from Theorem~\ref{maximal}.

The hypothesis of the second assertion is the analogue of Property P in \cite[Theorem~1.1]{Y} for the finite symmetric subset $G_0$ of $\Z^r$.
We adapt the merging and splitting argument in that proof.
Let $ab\mid U$ with $g=a+b\in X$, and let $W\in\mathcal A_D$ contain $g$.
Then $ab(-g)$ is zero-sum over $X$.
Merging $a,b$ in $U$ yields a minimal zero-sum sequence.
Replacing $g$ in $W$ by $a,b$ yields a zero-sum sequence of length $D+1$.
It has at least two factors, and each factor must contain one of the two new positions since $Wg^{-1}$ is zero-sum free.
It therefore has exactly two factors, and $3\in\sL(UW)$.
\end{proof}

\section{Powers and supports of sequences of length \texorpdfstring{$D$}{D}}\label{secstruct}

Let $U=g_1^{m_1}\cdot\ldots\cdot g_s^{m_s}\in\mathcal A_D$, where the $g_i$ are distinct and $m_i>0$ for every $i$.
Let $m=(m_1,\ldots,m_s)^t$, and let $\psi:\Z^s\to\Z^r$ be the homomorphism with $\psi(e_i)=g_i$.
By Lemma~\ref{split}, $\psi$ is onto.
Thus the group $\Lambda=\ker\psi$ of integer relations has rank $s-r$.
For integer vectors we use the componentwise order and denote the corresponding intervals by $[u,v]$.
For a sequence $V$ supported on $\supp(U)$ let $\nu_U(V)=(\vg_{g_i}(V))_{i=1}^s$.

\begin{theorem}\label{powers}
For every $U\in\mathcal A_D$ the following conditions are equivalent.
\begin{enumerate}
\item The only factorization of $U^2$ is $U\cdot U$.
\item If $V,W$ are nonempty proper subsequences of $U$ with $\sigma(V)=\sigma(W)$, then $V=W$.
\item $\Lambda=\Z m$.
\item $s=r+1$.
\end{enumerate}
When these conditions hold, every positive power of $U$ has a unique factorization.
For arbitrary $s$ one has
\begin{equation}\label{cube}
 \Lambda=\big\langle \nu_U(V):V\mid U^3,\ V\text{ minimal zero-sum}\big\rangle.
\end{equation}
\end{theorem}
\begin{proof}
A zero-sum subsequence of $U^2$ and its complement both factor into minimal zero-sum sequences, with the empty product allowed.
Thus (1) is equivalent to
\begin{equation}\label{box}
 \Lambda\cap[0,2m]=\{0,m,2m\}.
\end{equation}
If $\psi(a)=\psi(b)$ with $a,b\in[0,m]\setminus\{0,m\}$, then $m+a-b\in\Lambda\cap[0,2m]$ and $m+a-b\ne0,2m$.
Hence \eqref{box} implies $a=b$.
Conversely, if $v$ violates \eqref{box}, let $a,b$ be the positive and negative parts of $v-m$, so that $v-m=a-b$.
Then $a,b\in[0,m]$ and $\psi(a)=\psi(b)$.
Neither can be zero by minimality of $U$ and $v\notin\{0,m,2m\}$.
Their supports are disjoint, so neither equals $m$.
This proves the equivalence of (1) and (2).

We describe how to recover all relations from representations of subsets of the support sets.
For $g_i=x_{A_i}$ and $B\subseteq A_i$ or $B\subseteq A_i^c$, Lemma~\ref{split} yields a vector $c(B)\in[0,m]$ with $\psi(c(B))=x_B$.
Use one such representation for each $B$, with
\[
 c(\varnothing)=0,\qquad c(A_i)=e_i,\qquad c(A_i^c)=m-e_i.
\]
These prescriptions are consistent since $U$ contains no opposite pair.
Let $L$ be a subgroup of $\Lambda$ containing $m$.
Suppose that, for $B\subseteq A_i$ or $B\subseteq A_i^c$ and $B'\subseteq B$,
\begin{equation}\label{add}
 c(B)-c(B')-c(B\setminus B')\in L .
\end{equation}
Adding one point at a time on $A_i$ and its complement yields
\[
 \sum_{p\in A_i} c(\{p\})\equiv e_i\pmod L,\qquad
 \sum_{p\in A_i^c} c(\{p\})\equiv -e_i\pmod L.
\]
The sum over all $n$ points is therefore zero modulo $L$.
Since $\sum_{p=1}^n x_p=0$ generates the relations among the $x_p$, there is a homomorphism $\tau:\Z^r\to\Z^s/L$ with $\tau(x_p)=c(\{p\})+L$.
The first congruence shows that $\tau\psi(e_i)=e_i+L$ for every $i$.
Thus $\tau\psi$ is the natural homomorphism and $\Lambda\subseteq L$, proving $L=\Lambda$.

For \eqref{cube}, let $L$ be the group on its right-hand side.
It contains $m$.
The vector
\[
 m+c(B')+c(B\setminus B')-c(B)
\]
belongs to $\Lambda\cap[0,3m]$.
The corresponding zero-sum subsequence of $U^3$ factors into minimal zero-sum sequences, so its vector belongs to $L$.
This proves \eqref{add} and hence \eqref{cube}.

We prove (3) under assumption \eqref{box} by verifying \eqref{add} for $L=\Z m$.
First we claim that
\begin{equation}\label{mixed}
 -m\le u\le m,\quad \psi(u)\in G_0
 \quad\Longrightarrow\quad u\ge0\ \text{or}\ u\le0.
\end{equation}
Suppose $u$ has both a positive and a negative entry, and let $x=\psi(u)$.
Form the sequences with multiplicity vectors $m+u$ and $m-u$ and append $-x$ to the first and $x$ to the second.
Both are zero-sum.
A nontrivial factorization of either would have a nonempty zero-sum factor avoiding the appended position.
Its vector would be $m$ or $2m$ by \eqref{box}, although both $m+u$ and $m-u$ have an entry smaller than the corresponding entry of $m$.
Thus both sequences are minimal zero-sum, contradicting the fact that their lengths sum to $2D+2$.

For $B'\subsetneq B$ in \eqref{add}, let $u=c(B)-c(B')$.
Then $\psi(u)=x_{B\setminus B'}\in G_0$.
By \eqref{mixed} either $u$ or $m+u$ lies in $[0,m]$.
The representation of $x_{B\setminus B'}$ in this interval is unique by (2), so $u\equiv c(B\setminus B')\pmod{\Z m}$.
For $B'=B$ the congruence follows from $c(\varnothing)=0$.
This proves (3).

Finally, $\gcd(m_1,\ldots,m_s)=1$ by minimality of $U$.
Since $\rank\Lambda=s-r$, conditions (3) and (4) are equivalent.
Under (3) every nonempty zero-sum subsequence of a power of $U$ is itself a power of $U$.
This proves (1) and the assertion on all positive powers.
\end{proof}

The next lemma bounds the number of factors without assuming uniqueness of a factorization of a prescribed length.

\begin{lemma}\label{independent}
If $U^2=V_1\cdot\ldots\cdot V_l$ is a factorization other than $U\cdot U$, then the vectors $\nu_U(V_1),\ldots,\nu_U(V_l)$ are linearly independent.
In particular $l\le s-r$.
\end{lemma}
\begin{proof}
No $V_j$ equals $U$, since its complement would be $U$.
By minimality of $U$, each $V_j$ has a position $i_j$ in its multiplicity vector with $\vg_{g_{i_j}}(V_j)>m_{i_j}$.
The $i_j$ are distinct since the total multiplicity at $i$ is $2m_i$.
Restrict the matrix with columns $\nu_U(V_j)$ to the rows $i_1,\ldots,i_l$ in that order.
In each row the diagonal entry exceeds the sum of the other entries.
A nonzero vector in its kernel would contradict the row inequality at an index where its absolute value is largest.
Thus the columns are independent, and they lie in $\Lambda$.
\end{proof}

\begin{proposition}\label{support}
No $U\in\mathcal A_D$ has support of size $r+2$.
\end{proposition}
\begin{proof}
First we show that if $V\in\mathcal A_D$ has support of size $r+1$, then every $g\in G_0$ is the sum of a subsequence of $V$.
Let $v$ be the multiplicity vector of $V$ on its support.
By Lemma~\ref{split} and Theorem~\ref{powers}, there is a unique integral representation $c$ of $g$ on this support for which $0\le\sum_i c_i<D$.
Indeed, any two representations differ by an integral multiple of $v$, and their coordinate sums therefore differ by an integral multiple of $D=\sum_i v_i$.
If $c_i<0$ for some $i$, then $v+c$ has an entry smaller than $v_i$ at that index and has some positive entry since its sum is positive.
Form a sequence from $v+c$ by replacing each element with negative entry by its opposite and taking absolute values as multiplicities.
Any nonempty zero-sum subsequence would yield a nonzero multiple of $v$ with signs agreeing with $v+c$ at its nonzero entries and absolute values bounded by $|v_i+c_i|$ at every index $i$.
A positive multiple is excluded at the index with $c_i<0$ and a negative multiple at a positive entry of $v+c$.
The sequence is thus zero-sum free and has sum $g$.
After appending $-g$, any nonempty proper zero-sum subsequence or its complement would be a nonempty zero-sum subsequence of the original sequence.
Thus we obtain a minimal zero-sum sequence of length $1+\sum_i|v_i+c_i|\ge1+D+\sum_i c_i\ge D+1$, a contradiction.
Hence $c\ge0$ and $\sum_i c_i>0$.
The normalized representation of $-g$ is $v-c$, so $v-c\ge0$ as well.

Suppose some support of size $r+2$ occurs in $\mathcal A_D$.
On this ordered support let $U$ have lexicographically largest multiplicity vector $m$ among the members of $\mathcal A_D$ with this support.
By Theorem~\ref{powers} and Lemma~\ref{independent} there is a factorization $U^2=VW$ other than $U\cdot U$.
Both $V$ and $W$ have length $D$.
In the full support of $U$ their multiplicity vectors $v,w$ have average $m$.
Thus at least one of $V,W$, say $V$, has smaller support, since otherwise one vector would be lexicographically larger than $m$.
Lemma~\ref{split} implies $|\supp(V)|=r+1$.

Let $g$ be the only element of $\supp(U)\setminus\supp(V)$, let $j=\vg_g(U)$ and let $e=\nu_U(g)$.
There is a $T\mid V$ with sum $g$, and $2\le |T|<D$ since $g\notin\supp(V)$ and $g\ne0$.
Let $t=\nu_U(T)$.
Replacing each of the $2j$ positions occupied by $g$ in $W$ by $T$ yields a zero-sum sequence on $\supp(V)$, hence a power of $V$ by Theorem~\ref{powers}.
Consequently
\[
 w=lv+2j(e-t),\qquad l=1+\frac{2j(|T|-1)}{D}.
\]
Since $2m=(l+1)v+2j(e-t)$ and the nonzero entries of $v$ have greatest common divisor one, $l$ is odd.
The bounds $2\le |T|<D$ imply $1<l<2j+1$, whence $3\le l<2j$ and $j\ge2$.
For $h=\lceil j/l\rceil$ we have $1\le h<j$ and $j\le hl<2j$.
Indeed, $h=1$ if $l\ge j$, and otherwise $hl<j+l<2j$.
Now
\[
 v+h(e-t)=\left(1-\frac{hl}{2j}\right)v+\frac{h}{2j}w
 \ \le\ \frac{v+w}{2}=m .
\]
Both scalars of $v$ and $w$ in the middle expression lie in $[0,1/2]$ since $j\le hl<2j$ and $1\le h<j$.
The left-hand side is thus an integral relation with nonnegative entries, and its entry at $g$ is $h\in[1,j-1]$.
It therefore represents a nonempty proper zero-sum subsequence of $U$, a contradiction.
\end{proof}

\begin{corollary}\label{rankthree}
Suppose $\min\{|\supp(V)|:V\in\mathcal A_D\}=r+3$.
Choose an ordered support of size $r+3$ of a sequence in $\mathcal A_D$, and let $U\in\mathcal A_D$ have lexicographically largest multiplicity vector among the sequences with this support.
Then $\sL(U^2)=\{2,3\}$.
There exists an interval with maximal elasticity if and only if $X$ admits a zero-sum sequence of length three.
\end{corollary}
\begin{proof}
By Theorem~\ref{powers}, $U^2$ has a factorization other than $U\cdot U$.
Any factorization of length two would consist of members of $\mathcal A_D$, both with the full support of $U$ by minimality of the support size.
Since their multiplicity vectors have average $m$, lexicographic maximality forces both to be $m$.
Thus every other factorization has length three by Lemma~\ref{independent}.
Corollary~\ref{twothree} with $V=W=U$ proves the last assertion.
\end{proof}

\section{Hypercubes of dimensions at most six}\label{seclow}

The programs in the supplement verify the exact results for $r=4$ and a bound for certain supports when $r=6$.
Both use integer arithmetic and neither requires a value of $D$ as input.

\begin{proposition}\label{fourdim}
For $r=4$, all assertions of Theorem~\ref{low} hold.
\end{proposition}
\begin{proof}
We first describe the enumeration of the minimal zero-sum sequences.
For $1\le d\le4$ let $\pi:\Z^d\to\Z^{d-1}$ omit the last coordinate and let $h(S)$ be the last coordinate of $\sigma(S)$.
In dimension $d$ retain a nonempty sequence $S$ over $\pm(\{0,1\}^d\setminus\{0\})$ if $\sigma(\pi(S))=0$ and no nonempty proper subsequence $T\mid S$ satisfies
\begin{equation}\label{retain}
 \sigma(\pi(T))=0,\qquad
 \min\{0,h(S)\}\le h(T)\le\max\{0,h(S)\}.
\end{equation}
The projection $\pi$ acts on each element of a sequence.
The retained sequences of height zero are exactly the minimal zero-sum sequences in dimension $d$.

Start with the singletons $e_d,-e_d$ and, if $d>1$, all lifts of minimal zero-sum sequences from dimension $d-1$.
For a nonnegative vector in the smaller alphabet the last coordinate can be $0$ or $1$, and for its negative it can be $0$ or $-1$.
These initial sequences have minimal zero-sum projection, including the singleton with projection zero.
Test the products of all pairs of retained sequences with heights of opposite signs until no new sequence is retained.

We show that every retained sequence $S$ other than an initial sequence is a product of two shorter retained sequences.
By negating all elements if necessary we may assume $h(S)\ge0$.
Since $\pi(S)$ is not minimal zero-sum, some nonempty proper $V\mid S$ has zero-sum projection.
Either $h(V)<0$ or $h(V)>h(S)$ by \eqref{retain}, and in the latter case its complement has negative height.
Let $V\mid S$ have maximal height among the subsequences with $\sigma(\pi(V))=0$ and $h(V)<0$, and let $W=SV^{-1}$.
If $V$ were not retained, it would split into two nonempty sequences with zero-sum projections and nonpositive heights.
Neither height can be zero by \eqref{retain} for $S$.
Both heights would exceed $h(V)$, a contradiction.
If $W$ were not retained, it would split as $W_1W_2$ with zero-sum projections and nonnegative heights.
Both heights exceed $h(S)$ by \eqref{retain} for $S$, whence
\[
 h(V)<h(VW_1)=h(S)-h(W_2)<0,
\]
contrary to the maximality of $h(V)$.
Thus $V,W$ are retained and their heights have opposite signs.
Induction on $|S|$ proves completeness.

For termination, append $\max\{h(S),0\}$ and $\max\{-h(S),0\}$ to the multiplicity vector of each retained $S$.
No two distinct resulting vectors are comparable in the componentwise order by \eqref{retain}.
The finite-dimensional subsequence argument of Section~\ref{secpre} proves that only finitely many sequences are retained.

For $d=1,2,3,4$ the enumeration yields $1,5,41,1881$ minimal zero-sum sequences in that order.
We count $U$ and $-U$ separately if $U\ne -U$.
For $d=4$ the counts in order of increasing length from two to nine are
\[
 15,\quad50,\quad170,\quad406,\quad570,\quad450,\quad160,\quad60.
\]
Their sum is $1881$, so $D=\ell(5,1)=9$.
Let the weight of an element be the number of its nonzero coordinates.
The enumeration shows that all elements of $X$ have weight two or three.
The two-element subsets of $[5]$ and their complements form a single orbit under permutations and complementation.
Thus $G_0\setminus X$ consists exactly of the elements of weight one or four.
Of the $160$ minimal zero-sum sequences of length eight, $120$ have exactly one position in $G_0\setminus X$ and $40$ have exactly three.

Every zero-sum sequence of length three has an element in $G_0\setminus X$.
Indeed, up to negation its elements are $x,y,-(x+y)$ with $x,y$ nonnegative and their nonzero coordinates disjoint.
If both weights are at least two, then $x+y$ has weight four.
Theorem~\ref{maximal} now proves the assertion on maximal elasticity.

We next prove $\rho_{2m+1}\le9m+3$ for $m\ge1$.
By \eqref{endpoints} it suffices to exclude $9m+4\in\cU_{2m+1}$.
If $2m+1,9m+4\in\sL(S)$, then $18m+8\le|S|\le18m+9$.
For $|S|=18m+9$ the shorter factorization consists of members of $\mathcal A_D$, so $\supp(S)\subseteq X$.
The longer one would require a factor of length three over $X$, a contradiction.
For $|S|=18m+8$ the shorter factorization has one factor of length eight and all others of length nine.
Thus the number of positions in $G_0\setminus X$ is odd, but the longer factorization consists of opposite pairs and $X=-X$, a contradiction.

It remains to exclude $12\in\cU_3$.
Let $S=U_1U_2U_3$ be a factorization with $|U_1|\ge|U_2|\ge|U_3|$ and let $R$ be the sequence remaining after removing as many opposite pairs as possible.
Then $|R|=\|z(S)\|_1$.
If $12\in\sL(S)$, then $24\le l=|S|\le27$.
In a factorization of length twelve the sum of $|V|-2$ over the factors $V$ equals $l-24$.
The factors of length greater than two contain at least $|R|$ elements in total.
Since $|V|\le3(|V|-2)$ for $|V|\ge3$, we obtain $|R|\le3(l-24)$.
Enumeration of all unordered triples, allowing repetitions, yields the following minima.
\[
 \setlength{\arraycolsep}{3pt}
 \begin{array}{|c|c|c|c|c|c|c|c|}\hline
 (|U_1|,|U_2|,|U_3|)&(9,9,9)&(9,9,8)&(9,9,7)&(9,8,8)&(9,9,6)&(9,8,7)&(8,8,8)\\ \hline
 \min |R|&7&6&5&5&4&4&6\\ \hline
 \end{array}
\]
This excludes $l=24,25$.
For $l=27$ there is no zero-sum subsequence of length three, so the only possible factor of length greater than two is a single factor of length five.
This contradicts $|R|\ge7$.
For $l=26$ we have $6\le |R|\le3(l-24)=6$.
Equality forces two factors of length three and ten pairs.
Since $(26-|R|)/2=10$, the ten pairs account for all possible cancellations and the two factors of length three have product $R$.
The program finds exactly $720$ unordered triples of type $(9,9,8)$ with $|R|=6$, allowing repetitions, and checks that each resulting $R$ has exactly one position in $G_0\setminus X$.
The two factors of length three require at least two such positions, a contradiction.

For the lower bounds, the first program checks two explicit products of three and five minimal zero-sum sequences.
The first is a product of eleven opposite pairs and the second is a product of twenty-one opposite pairs.
Thus $\rho_3=11$ and $\rho_5=21$.
The enumeration and $V(-V)$ for minimal zero-sum $V$ of each length from two to nine imply $\cU_2=[2,9]$, since $\cU_1=\{1\}$.
By \eqref{sum} we have $[2m,9m]\subseteq\cU_{2m}$ and $[3,10]\subseteq\cU_3$.
Thus $[3,11]\subseteq\cU_3$ and $[5,20]\subseteq\cU_2+\cU_3\subseteq\cU_5$.
Including the two upper endpoints just obtained, we infer
\[
 [2m+1,9m+3]\subseteq\cU_5+\cU_{2m-4}\subseteq\cU_{2m+1}
 \qquad(m\ge3).
\]
This proves the endpoint formulas and $[k,\rho_k]\subseteq\cU_k$ for every $k\ge2$.
If $j=\lambda_k$, then $j\ge2$ and $k\in\cU_j$.
For $j\le i\le k$ we have $i\le k\le\rho_j\le\rho_i$, so $k\in\cU_i$ and $i\in\cU_k$.
This proves the interval assertion.
\end{proof}

\begin{proposition}\label{sixdim}
If $r=6$, then $3D-1\in\cU_6$.
\end{proposition}
\begin{proof}
Let $n=7$ and $U\in\mathcal A_D$.
Whenever $D-1\in\cU_2$, we have $3D-1=(D-1)+D+D\in\cU_6$ by \eqref{sum}.
If two positions of $U$ have sum in $G_0$, Lemma~\ref{merge} yields $D-1\in\cU_2$, and the assertion follows.
Otherwise, after negation if necessary, the point multiplicity $h$ satisfies $h\le D/2$.
By \eqref{intersect} all sets corresponding to elements of $U$ have size at least three.
No set has size six since another set must contain its missing point.
The average size is $7h/D\le7/2$, so some set has size three.

If some set has size five, $X$ contains all elements corresponding to sets of sizes two and three, by complementation and permutation.
A partition of $[7]$ into sets of sizes $2,2,3$ yields a zero-sum sequence of length three over $X$.
Now \eqref{three} implies $3D-1\in\cU_6$.

It remains to consider three-element and four-element sets.
Call two distinct sets $A,B$ compatible if $A\cap B\ne\varnothing$ and $A\cup B\ne[7]$.
The sets in the support of $U$ are pairwise compatible.
We prove that every minimal zero-sum sequence supported on such a family of three-element and four-element sets has length at most $35$.

First we exhibit minimal zero-sum sequences of lengths $34$ and $35$ over $G_0$.
An integer $b\in[1,63]$ represents the vector of its six binary digits, starting with the units digit.
Negative multiplicities indicate that the opposite vector is used with the absolute multiplicity.
\[
 \begin{array}{|c|c|c|}\hline
 \text{Length}&\text{Vectors}&\text{Signed multiplicities}\\ \hline
 34&(20,51,46,7,45,11,26)&(6,1,3,-5,-4,8,-7)\\ \hline
 35&(52,35,56,19,29,14,22)&(-6,4,2,-7,3,-5,8)\\ \hline
 \end{array}
\]
For each row, let $B$ be the matrix of the seven columns listed there.
The $i$th signed multiplicity is $(-1)^{i-1}$ times the determinant of $B$ with column $i$ removed.
These identities may be checked by expansion of the determinants.
The signed minors form a relation by expansion along a repeated row.
They are nonzero and their greatest common divisor is one, so the matrix has rank six and this relation generates its integer kernel.
After changing signs as indicated, only the empty and the full subsequences can have sum zero.
This proves minimality.

We describe the finite verification of the upper bound.
Form the graph on all three-element and four-element subsets of $[7]$ with compatibility as adjacency.
Every support under consideration belongs to a maximal clique.
The enumeration uses the maximal clique algorithm of Bron and Kerbosch \cite{BK}.
We include the details of the restrictions on the search, since they determine which supports must be checked.

At a clique $R$ the recursion partitions all possible extensions by one vertex into two lists $P,Q$.
Only vertices of $P$ may still be added, and a clique is output exactly when both lists are empty.
If $P\cup Q$ is nonempty, let $u\in P\cup Q$.
Every maximal clique extending $R$ and avoiding $Q$ contains a vertex of $P$ not adjacent to $u$, possibly $u$ itself.
Otherwise $u$ could be added.
For each such vertex $v$ in turn, recurse on $R\cup\{v\}$ with the two lists restricted to neighbors of $v$, then move $v$ from $P$ to $Q$.
This visits every admissible maximal extension at the first branch containing one of its vertices, and the move to $Q$ prevents repetitions.

We first run the recursion with the three-element sets alone.
Two such sets are compatible precisely when they intersect.
The $6127$ maximal intersecting families form $15$ orbits under permutations of $[7]$.
For each representative $\mathcal P$ we run the recursion on the full graph, starting with $R=\varnothing$, with $P$ consisting of $\mathcal P$ and all four-element sets, and with $Q$ consisting of the other three-element sets.
This retains maximality in the full graph.
Indeed, the three-element sets in any maximal clique form an intersecting family, possibly empty, and extend to a maximal intersecting family.
After a permutation this family is one of the chosen $\mathcal P$.
The clique is then disjoint from the initial $Q$ and is included in the enumeration.
The $37266$ outputs, with possible repetitions between runs, reduce to $1201$ representatives under permutations and simultaneous complementation.
The largest clique has size $26$.
Both operations preserve minimality and length.

For each representative $\mathcal R$ we generate the nonnegative integer solutions of the six coordinate equations, imposing one equation at a time.
This is a version of the successive intersection method discussed by Bruns and Ichim \cite[Section~7]{BI}.
We verify that the reduction in the program preserves the generation property.
Let the columns be the vectors $x_A$ corresponding to the vertices of the clique.
Initially the unit vectors generate all nonnegative multiplicity vectors.
Suppose $\mathcal B$ generates the nonnegative integer solutions of the equations already imposed, and let $f$ be the linear form in the next equation.
For $b,c\in\mathcal B$ with $f(b)f(c)<0$, consider $x=b+c$.
Adjoin $x$ to $\mathcal B$ unless some $v\in\mathcal B$ satisfies
\begin{equation}\label{reduce}
 v\le x,\qquad \min\{0,f(x)\}\le f(v)\le\max\{0,f(x)\}.
\end{equation}
All vectors in $\mathcal B$ are nonzero.
Process the pairs in order of increasing $\|x\|_1$, adding all new pairs of opposite signs to the queue.
Every new pair has larger total length than the pair that produced the new vector.

The queue is exhausted after finitely many steps.
For each vector $b$ adjoined while imposing this equation, consider the vector $(b,\max\{f(b),0\},\max\{-f(b),0\})$.
If $b$ was adjoined before $c$, the vector for $b$ cannot be componentwise at most the vector for $c$, since then $v=b$ would satisfy \eqref{reduce} for $x=c$.
The subsequence argument in Section~\ref{secpre} shows that only finitely many vectors are adjoined.
The initial set is finite and each pair enters the queue at most once.
The program checks the range of the multiplicities before forming each sum.

We claim that, after the queue is exhausted, every nonzero solution $z$ of the previous equations in $\N_0^{|\mathcal R|}$ is a sum of vectors in $\mathcal B$ whose values under $f$ are either all nonnegative or all nonpositive.
We use induction on $\|z\|_1$.
Among all representations of $z$ by $\mathcal B$ minimize the sum of the absolute values of $f$ on the summands.
If two summands $b,c$ have $f(b)f(c)<0$, then for $x=b+c$ some $v\in\mathcal B$ satisfies \eqref{reduce}, possibly $v=x$.
The remainder $x-v$ solves the previous equations, and if nonzero it has smaller length than $z$.
By induction it is a sum with all values of $f$ of the same weak sign.
By \eqref{reduce},
\[
 |f(v)|+|f(x-v)|=|f(x)|<|f(b)|+|f(c)|.
\]
Replacing $b,c$ by $v$ and the summands of $x-v$ contradicts the minimum.
This proves the claim, including the initial case of length one.
When $f(z)=0$, every summand must therefore satisfy $f=0$.
Keeping only the vectors on which $f$ vanishes yields a generating set for the enlarged system.

After the sixth equation every minimal nonzero solution belongs to the final generating set, since a sum of two or more nonzero solutions cannot be minimal.
The maximum length of a generator over the $1201$ representatives is $35$.
For generators with more than seven nonzero entries it is $33$.
Thus $|U|\le35$ when the support of $U$ consists of pairwise compatible three-element and four-element sets.
In this case the second row of the table yields $35\le D=|U|\le35$.
The sequence $V$ in the first row then has length $34=D-1$, and $2,D-1\in\sL(V(-V))$ proves $D-1\in\cU_2$ and hence $3D-1\in\cU_6$.
The equality $D=35$ was used only in the case of a longest sequence on a compatible family of three-element and four-element sets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{low}]
For $2\le r\le5$ the assertion on eventual intervality follows from Lemma~\ref{merge} and Corollary~\ref{four}.
Proposition~\ref{fourdim} proves the additional assertions for $r=4$.
For $r=6$, Proposition~\ref{sixdim} yields $3D-1\in\cU_6$.
Thus $t=3$ satisfies the condition in Theorem~\ref{main}(2) for $2\le r\le6$, and $t=1$ already suffices for $2\le r\le5$.
\end{proof}

\begin{proposition}\label{universal}
Let $r=4$.
There exists a nonempty zero-sum sequence $S_0$ over $G_0$ with $\sL(S_0)=[4,16]\cup\{18\}$ such that for every nonempty zero-sum sequence $S$ over $G_0$ with $\rho(\sL(S))=9/2$, and with $k=\min\sL(S)$ and $l=\max\sL(S)$, we have
\begin{equation}\label{universalLengths}
 \sL(S_0S)=[k+4,l+16]\cup\{l+18\}.
\end{equation}
Among all nonempty zero-sum sequences of maximal elasticity whose product with every sequence of maximal elasticity has a set of lengths missing only its maximum minus one, the smallest possible minimum factorization length is four.
\end{proposition}
\begin{proof}
We first construct $S_0$.
An integer $b\in[1,15]$ denotes the vector of its four binary digits, starting with the units digit, and $-b$ denotes its negative.
The following products denote sequences in this notation:
\[
 \begin{aligned}
 U&=3^3(-5)(-6)(-11)^2(12)^2, & V&=3^2(-5)9^2(-11)^3(14),\\
 P&=3(-6)(-9)(12), & Q&=3(-6)(-11)(14),\\
 R&=9(-11)(-12)(14), & F&=3^2(-5)9(-11)^2(12),\\
 W&=3(-5)6\cdot9(-11)(12)(-14).&&
 \end{aligned}
\]
All seven sequences have sum zero.
For the matrix with columns $(3,5,6,11,12)$, the signed $4\times4$ minors obtained by deleting one column in turn are $(-3,1,1,2,-2)$.
For the matrix with columns $(3,5,9,11,14)$ they are $(2,-1,2,-3,1)$.
Each matrix has rank four and the listed integers have greatest common divisor one, so the respective integer kernels are generated by these vectors.
Negating the first vector yields the signed multiplicities of $U$, and the second vector yields those of $V$.
Thus $U,V\in\mathcal A_D$.
Every element of $P,Q,R,F,W$ belongs to $X$ by Proposition~\ref{fourdim}, and these sequences have no opposite pair.
Since $X$ admits no zero-sum sequence of length three, a nontrivial factorization of any of these sequences would contain at least two factors of length at least four each, contrary to the fact that the sequence has length four or seven.
Thus all seven sequences are minimal zero-sum.

Let $S_0=U(-U)V(-V)$.
We have $|S_0|=36$, $4,18\in\sL(S_0)$, and hence $\min\sL(S_0)=4$, $\max\sL(S_0)=18$ and $\rho(\sL(S_0))=9/2$ by \eqref{endpoints}.
By Theorem~\ref{low}, $17\notin\sL(S_0)$.
For each row in the following table, the product in the middle column divides $S_0$ and its quotient in $S_0$ is a product of the indicated number of opposite pairs.
These assertions follow by comparing multiplicities at each element, and are also verified by \texttt{four.cjs} in the supplement.
\[
 \renewcommand{\arraystretch}{1.06}
 \begin{array}{|c|l|c|}\hline
 \text{Length}&\text{Product of minimal zero-sum sequences}&\text{Opposite pairs}\\ \hline
 4&U(-U)V(-V)&0\\ \hline
 5&UV(-Q)(-F)^2&0\\ \hline
 6&Q(-Q)F^2(-F)^2&0\\ \hline
 7&F^2(-F)(-Q)(-W)&2\\ \hline
 8&F^2(-F)^2&4\\ \hline
 9&UR(-P)(-V)&5\\ \hline
 10&QF(-P)(-V)&6\\ \hline
 11&U(-U)&9\\ \hline
 12&F(-Q)(-W)&9\\ \hline
 13&F(-F)&11\\ \hline
 14&P(-P)R(-R)&10\\ \hline
 15&Q(-P)(-R)&12\\ \hline
 16&P(-P)&14\\ \hline
 18&1&18\\ \hline
 \end{array}
\]
Here $1$ denotes the empty sequence.
For example, $UV=QF^2$, and the quotient for length seven is $3(-3)(-11)(11)$.
The table proves $\sL(S_0)=[4,16]\cup\{18\}$.

We next show that, for any dimension $r\ge2$ and any nonempty zero-sum sequence $T$ over $G_0$, consecutive elements $a<b$ of $\sL(T)$ satisfy $b-a\le D-2$.
We use induction on $|T|$.
If there is a common factor in two factorizations of lengths $a,b$, removing that factor yields consecutive lengths $a-1,b-1$ of the remaining sequence, and the assertion follows by induction.
Otherwise let $A$ be a factor in the factorization of length $a$.
In the factorization of length $b$, there is a product $B$ of $s\le |A|\le D$ factors such that $A\mid B$, since the positions for $A$ belong to at most $|A|$ factors.
If $B=A$, minimality of $A$ implies $s=1$, contrary to the absence of a common factor.
Thus $BA^{-1}$ is a nonempty zero-sum sequence.
Replacing these $s$ factors by $A$ and a factorization of $BA^{-1}$ yields a length $c\in\sL(T)$ with $c\ge b-s+2\ge b-D+2$.
If $c\le a$, the desired bound follows.
Otherwise $c\ge b$ and $a-1,c-1\in\sL(TA^{-1})$.
Let $d$ be the smallest element of $\sL(TA^{-1})$ greater than $a-1$.
Since $d+1\in\sL(T)$, we have $d\ge b-1$ and the induction hypothesis yields $b-a\le d-(a-1)\le D-2$.

Returning to dimension four, let $S$ satisfy the hypothesis of the proposition.
The bound just proved implies that the intervals $[j+4,j+16]$, for consecutive $j\in\sL(S)$, overlap because $D-2=7$.
Consequently $[k+4,l+16]=\sL(S)+[4,16]\subseteq\sL(S_0S)$ and $l+18\in\sL(S_0S)$.
Since $|S_0S|=9(k+4)=2(l+18)$, the endpoints are attained and $S_0S$ has maximal elasticity.
By Theorem~\ref{low} its set of lengths lacks $l+17$, proving \eqref{universalLengths}.

It remains to prove optimality.
A sequence of maximal elasticity has minimum factorization length even, since $|S|=9k=2l$.
If this minimum is two, there is an $A\in\mathcal A_D$ such that the sequence is $A(-A)$: its two length-nine factors have no opposite pairs internally and their product has equally many elements of both signs at each vector.
We show that every $A\in\mathcal A_D$ has support of size five.
In the representation by subsets of $[5]$, let $x_{ij}=x_{\{i,j\}}$ for distinct $i,j\in[5]$.
The sequence $U$ constructed above is
\[
 U=x_{12}^3(-x_{13})(-x_{23})x_{35}^2x_{34}^2.
\]
Under permutations of the five points there are $5\binom42=30$ distinct sequences: the point playing the role of $3$ and the unordered pair playing the roles of $1,2$ determine the sequence, and are determined by its two single negative edges and its edge of multiplicity three.
The negatives of these sequences are another $30$ distinct sequences, since their edges of multiplicity three correspond to three-element subsets of $[5]$ instead of two-element subsets.
They all have length nine and are minimal zero-sum, and by Proposition~\ref{fourdim} there are exactly $60$ such sequences, so these exhaust $\mathcal A_D$.
In particular $|\supp(A)|=5$ for every $A\in\mathcal A_D$.

By Theorem~\ref{powers}, the integer relations on $\supp(A)$ are the integer multiples of its multiplicity vector.
A minimal zero-sum sequence over $\supp(A)\cup(-\supp(A))$ is either an opposite pair or contains no opposite pair.
In the latter case its signed multiplicities on $\supp(A)$ are a nonzero integer multiple of the multiplicity vector of $A$.
All entries of that vector are positive, so minimality forces the integer multiple to be $1$ or $-1$.
Thus only $A,-A$ and the opposite pairs can occur in a factorization of $(A(-A))^2$.
The numbers of factors $A$ and $-A$ must agree and are each in $\{0,1,2\}$, and all remaining factors are opposite pairs.
It follows that $\sL((A(-A))^2)=\{4,11,18\}$.
Taking $S=A(-A)$ excludes every candidate with minimum factorization length two, which proves optimality.
\end{proof}

In particular, for every $m\ge2$ there exists a sequence $S_m$ of maximal elasticity with $\sL(S_m)=[2m,9m-2]\cup\{9m\}$, by taking $S_2=S_0$ and $S_m=S_0(U(-U))^{m-2}$ for $m\ge3$.
If $m=1$, the classification used in the proof shows that every sequence of maximal elasticity with minimum factorization length two has set of lengths $\{2,9\}$.

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}